%% file: main.tex
\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={One-factorizations under a one-sided spectral gap},pdfauthor={Emma Vine},
  pdfsubject={Graph factorization and edge colouring},
  pdfkeywords={One-factorization, spectral gap, expander, perfect matching, edge colouring}}
\usepackage[capitalise,noabbrev]{cleveref}
\input{notation}

\input{lean-status}
\begin{document}
\title[One-factorizations and a one-sided gap]{One-factorizations under a one-sided spectral gap}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{January 1, 2027}
\begin{abstract}
Let $G$ be a simple $d$-regular graph of even order $n$.
We prove that for some absolute $a>0$, if $d$ is sufficiently large
and the second largest adjacency eigenvalue is at most $d-d^{1-a}$,
then $G$ has a one-factorization. The least eigenvalue is unrestricted.
For numbered factors the logarithm of the number of factorizations,
divided by $nd/2$, is $\log d-2+O(d^{-c})$ for an absolute $c>0$,
uniformly in $n$ and $G$. This gives the exponential base sought by
Ferber and Jain even when $d$ grows arbitrarily slowly with $n$.
The same conclusions hold under an edge expansion condition.
\leanabstract
\end{abstract}
\maketitle
\input{introduction}
\input{outline}
\input{tools}
\input{sampling}
\input{bisections}
\input{weights}
\input{assignments}
\input{closing}
\input{entropy}

\input{double}
\input{partial}
\input{reserve}
\input{conclusion}
\leansection
\input{disclosure}

\input{references}
\end{document}

%% file: notation.tex
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\DeclareMathOperator{\Prob}{\mathbb P}
\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\ceil}[1]{\lceil#1\rceil}
\newcommand{\floor}[1]{\lfloor#1\rfloor}
\newcommand{\Col}{\operatorname{Col}}
\newcommand{\cut}{\partial}
\newcommand{\bd}{\mathsf h}
\newcommand{\dbl}[1]{\widetilde{#1}}

\newcommand{\cF}{\mathcal F}

\newcommand{\smallgap}{\medskip\noindent}
\allowdisplaybreaks[1]

%% file: lean-status.tex
\newcommand{\leanabstract}{The existence and counting theorems have been verified in Lean~4.}
\newcommand{\leansection}{%
\section*{Formal verification}
The formalization uses Lean 4.36.0 and Mathlib v4.36.0. In the
namespace \texttt{SpectralFactors}, \texttt{eigen\_existence} and
\texttt{eigen\_counting} prove \cref{thm:exist,thm:count}.
The hypothesis reads the second entry of the decreasing list of real
adjacency eigenvalues, with multiplicity. It implies the Rayleigh
inequality on the orthogonal complement of the constants, which is
the hypothesis of \texttt{existence} and \texttt{counting}.
The two statements of \cref{thm:edge} are
\texttt{boundary\_existence} and \texttt{boundary\_counting}.

Edges are two-element sets. A factorization assigns a perfect matching
to each of $d$ labels and uses each edge exactly once. The count is
positive and satisfies the absolute error bound in \eqref{eq:count}.
The degree threshold precedes the choice of the vertex type and the
graph. The public statements quantify the constants existentially.
The example in the introduction, the conversion to unnumbered factors
and the historical comparisons are outside these six statements.
The proofs use only the standard axioms of Lean.
}

%% file: introduction.tex
\section{Introduction}

A one-factorization of a graph is a partition of its edges into perfect
matchings. We count the factors in order. Thus $\Col(G)$ is the number
of proper edge colourings of a $d$-regular graph with the colours
$1,\ldots,d$. Throughout, graphs are finite, simple and undirected.
Write $n$ for the number of vertices, $M=nd/2$ for the number of edges,
and
\[
 d=\lambda_1\ge\lambda_2\ge\cdots\ge\lambda_n
\]
for the adjacency eigenvalues, repeated with multiplicity. Logarithms
are natural. All assertions about even order assume $n>0$.

\begin{theorem}[Existence]\label{thm:exist}
There are absolute constants $a>0$ and $d_0$ such that every
$d$-regular graph $G$ of even order with $d\ge d_0$ and
\begin{equation}\label{eq:spectral}
 \lambda_2\le (1-d^{-a})d
\end{equation}
has a one-factorization.
\end{theorem}

\begin{theorem}[Counting]\label{thm:count}
There are absolute constants $a,c,K>0$ and $d_0$ such that under
\eqref{eq:spectral}, for every $d$-regular graph $G$ of even order
with $d\ge d_0$, we have $\Col(G)>0$ and
\begin{equation}\label{eq:count}
 \left|\frac{\log\Col(G)}M-(\log d-2)\right|\le Kd^{-c}.
\end{equation}
\end{theorem}

There is no lower bound on $\lambda_n$. For instance, start with
$K_{d,d}$, remove two disjoint edges and join their endpoints within
each side. The change to the adjacency matrix has operator norm at
most two, by its absolute row and column sums. Hence $\lambda_2\le2$
and $\lambda_n\le-d+2$. For $d\ge3$ the graph contains a triangle.
This example lies close to the bipartite case even though the usual
bipartite factorization argument no longer applies.

The conclusions follow from an edge expansion condition. For a graph
$J$ on $U$ write $\cut_J S$ for the set of edges with exactly one end
in $S$. We write $\bd(J)\ge b$ if
\[
 |\cut_J S|\ge b\min\{|S|,|U\setminus S|\}\qquad(S\subseteq U).
\]
The support $U$ will always be specified, including isolated vertices.
The condition is automatic when $|U|\le1$.

\begin{theorem}[Edge expansion]\label{thm:edge}
Both \cref{thm:exist,thm:count} hold with \eqref{eq:spectral}
replaced by
\begin{equation}\label{eq:edge}
 \bd(G)\ge \tfrac12 d^{1-a}.
\end{equation}
\end{theorem}

Indeed, for $0<|S|\le n/2$ the vector $f=\ind_S-|S|\ind_V/n$ is
orthogonal to the constants. Its Laplacian energy satisfies
\[
 |\cut_G S|\ge(d-\lambda_2)\|f\|^2
       =(d-\lambda_2)|S|(1-|S|/n).
\]
Thus \eqref{eq:spectral} implies \eqref{eq:edge}.
The use of edge expansion matters. Li, Li, Methuku and Tang
\cite[Theorem~1.8]{LLMT} give regular vertex expanders of even order
whose chromatic index is $d+1$.

\subsection{The counting question}
For papers listed with an arXiv identifier, theorem numbers refer
to the preprints.
Put $\Lambda=\max_{j\ge2}|\lambda_j|$. Ferber and Jain
\cite[Theorems~1.1 and~1.6]{FJ} proved existence for
$\Lambda\le d^{1-\eps}$ for each fixed $\eps>0$ and large $d$.
For $\Lambda\le d^{0.9}$ they obtained a counting lower bound of
exponential base $(1-o(1))d/(2e^2)$ with exponent $M$.
In the third item of \cite[Section~7]{FJ} they asked for the base
$d/e^2$ in the pseudorandom setting, including degrees below the
polylogarithmic range. \Cref{thm:count} gives this base with an error
of order $d^{-c}$ in its logarithm, uniformly as $d\to\infty$.
For unordered factors one divides by $d!$, at a cost of
$O((\log d)/n)$ per edge. A multiplicative asymptotic for the count,
and estimates for fixed $d$ as $n$ grows, are separate questions.

For existence, Ferber, Frederickson, Mao, Yepremyan and Zhu
\cite[Theorem~1.3 and Corollary~1.4]{FFMYZ} already allow
$\Lambda\le d/12$. They obtain a decomposition into at most
$\log_2 d+36$ regular bipartite spanning graphs. We use more parts
and allow a one-sided gap of relative size $d^{-a}$. The question in
\cite[Section~7]{FJ} concerning a constant additive gap remains open
here.

For $d\ge(1/2+n^{-1/C})n$ with a suitable absolute $C$, Ferber, Jain
and Sudakov \cite[Theorem~1.2]{FJS} obtained the lower bound with the correct
exponential base and a power error, without a pseudorandomness
hypothesis. The matching upper bound follows from \cref{lem:count}.
We use their idea of setting aside a regular graph before counting
partial factorizations. A much sharper estimate, with relative error
$o(1)$ in the number itself, is stated for $d\ge c_0n$ and
$\Lambda\le dn^{-\delta}$ with fixed positive $c_0,\delta$
in the abstract of \cite{dense}. The hypergraph resolution theorem of Hou and Zhang
\cite[Theorem~2.3]{HZ} also gives an exponential estimate under
structural assumptions which for graphs require linear degree.
Here $n$ can be arbitrarily large compared with $d$.

%% file: outline.tex
\section{How the two counting arguments fit together}\label{sec:plan}

We first prove existence for every graph satisfying \eqref{eq:edge}.
The construction partitions the graph into spanning regular bipartite
subgraphs. When a cut contains almost all the edges, we can count
enough such partitions by keeping track of the choices on that cut.
For the remaining graphs a different count is more efficient. We
construct many partial colourings, use a reserve to complete their
colour classes and then apply the existence result to the leftover
regular graph. The order of these arguments prevents a circular use of
the counting estimate.

Throughout, $G$ is $d$-regular of even order. For the first
construction we use an integer $R$ and write $u=1/R$.
We work in the range
\begin{equation}\label{eq:scale}
 R\ge 10^6,\qquad d\ge R^{40000},\qquad 100\log(d+1)\le R .
\end{equation}
The large exponents serve to separate the errors in three integer
adjustments. No attempt is made to optimize them.

\begin{proposition}\label[proposition]{prop:near}
Let \eqref{eq:scale} hold and suppose $\bd(G)\ge ud/2$.
Then $G$ has a one-factorization. If some cut leaves at most $uM$
edges outside it, then also
\[
  M^{-1}\log\Col(G)\ge \log d-2-100u\log(d+1).
\]
\end{proposition}

To see the difficulty
in \cref{prop:near}, start with a maximum cut. Its two sides need
not have equal sizes, and the degrees within a side can vary from zero
to $d/2$. An ordinary random bisection can supply many bipartite
pieces, but a fixed factor loss in the number of choices per edge
would spoil the term $-2$. We bias the bisections at individual
vertices, assigning most crossing edges a weight close to one in most
admissible pieces. A second adjustment of the bias at high-degree
vertices controls fluctuations even when the internal edges are
concentrated in a few stars. Equalities of sizes and degrees are
restored by moving edges between pieces and then taking subgraphs
with prescribed degrees.

Taking $R=\ceil{d^{1/100000}}$ proves the existence part of
\cref{thm:edge} from \cref{prop:near}. The next proposition uses
only that existence result.

\begin{proposition}\label[proposition]{prop:far}
There is an absolute $b>0$ such that for all large $d$, if
$\bd(G)\ge d^{1-b}/2$ and every cut leaves more than $d^{-b}M$
edges outside it, then
\[
  M^{-1}\log\Col(G)\ge\log d-2-5d^{-b}.
\]
\end{proposition}

This time the bipartite double cover expands. It supplies a regular
reserve that still expands after two kinds of sampling. Some edges of
each partial matching are released so that the uncovered vertices
admit many edges of the reserve. Each reserve edge receives at most
one proposed colour. We can then find a perfect matching for each
uncovered set separately.

All degree thresholds in the proof are independent of $n$. In
particular, we cannot pay a factor $n$ in a union bound for a local
failure. \Cref{sec:sampling} gives a common way of certifying the
simultaneous sampling conditions. \Cref{sec:bisections,sec:weights,sec:assign,sec:closing,sec:entropy}
prove \cref{prop:near}, and
\cref{sec:double,sec:partial,sec:reserve} prove \cref{prop:far}.
We combine the estimates in \cref{sec:end}.

%% file: tools.tex
\section{Counting and adjusting parts}\label{sec:tools}

We identify a graph with its edge set when taking intersections,
unions or differences. Write $d_J(x)$ for its degree at $x$ and
$J[S]$ for its induced subgraph on $S$. A partition into indexed
parts may have empty parts.

\begin{lemma}\label[lemma]{lem:count}
Suppose $\cF$ is a family of partitions of $G$ into $k\ge1$
spanning bipartite regular graphs, with fixed respective degrees
$r_1,\ldots,r_k$ of sum $d\ge1$. Then
\[
  |\cF|\exp\{M(\log d-\log k-2)\}\le \Col(G).
\]
For every $d$-regular $G$ with $d\ge1$ and $\Col(G)>0$ we also have
\[
 M^{-1}\log\Col(G)\le\log d-2+2(1+\log d)^2/d.
\]
\end{lemma}

\begin{proof}
A positive-degree regular bipartite graph on $n$ vertices has equal
parts. At degree $j$, the van der Waerden permanent bound
of Egorychev and Falikman (see \cite{Gurvits}) gives at least $(j/e)^{n/2}$ perfect matchings, by
dividing the bipartite adjacency matrix by $j$ and using
$m!\ge(m/e)^m$. Successive removal therefore gives at least
$\exp\{(n/2)(r\log r-2r)\}$ ordered factorizations at degree $r$,
also true for $r=0$ with $0\log0=0$. Allocate consecutive colour
intervals of lengths $r_i$. The final colouring recovers each part
as the union of its colours. The lower bound follows from
$\sum r_i\log r_i\ge d\log(d/k)$.

In a $j$-regular graph with $j\ge1$ the number of perfect matchings is at
most $(j!)^{n/(2j)}$ \cite[Theorem~1.1]{AF}. Indeed, an ordered pair
gives doubled edges and alternating even cycles. Order the vertices
and orient each cycle by following the first matching at its smallest
vertex. This encodes the pair in a permutation supported by the
adjacency matrix, so the Br\'egman bound applies. Successive removal
bounds $M^{-1}\log\Col(G)$ by
$d^{-1}\sum_{j=1}^d\log(j!)/j$. Integrating $\log x$ gives
$\log(j!)\le j\log j-j+1+\log j$. Use this estimate again at $d$ and
$\sum_{j=1}^d 1/j\le1+\log d$ to obtain the stated error.
\end{proof}

\begin{lemma}[Covering words]\label[lemma]{lem:hamming}
Over an alphabet of size at most $d+1$, at most
\[
 \exp\{m/(d+1)+2s\log(d+1)\}
\]
words of length $m$ differ from a fixed word in at most $s$ positions.
\end{lemma}
\begin{proof}
Give each differing letter weight $(d+1)^{-2}$ and each agreement
weight one. The total product weight is at most
$(1+1/(d+1))^m$, and each word in the ball contributes at least
$(d+1)^{-2s}$.
\end{proof}

\begin{lemma}[Prescribed degrees]\label[lemma]{lem:flow}
Let $J$ be bipartite on $A\cup B$, with parts $A,B$ and
$\bd(J)\ge b\ge0$. Suppose $0\le\beta\le z\le1-\beta$. If
integers $g(x)$ have equal sums on the two parts and
$|g(x)-z d_J(x)|\le\beta b$ for all $x$, some subgraph of $J$
has degrees $g$.
\end{lemma}
\begin{proof}
For at most one vertex the assertion follows from equality of sums.
Otherwise singleton cuts give $0\le g(x)\le d_J(x)$.
For $X\subseteq A$, $Y\subseteq B$ write $p=e_J(X,B\setminus Y)$
and $q=e_J(A\setminus X,Y)$. The signed error in
$g(X)-g(Y)$, with $g(S)=\sum_{x\in S}g(x)$, is opposite to that on
the complement. Its absolute value is at most
$\beta|\cut_J(X\cup Y)|=\beta(p+q)$. Hence
\[
 g(X)-g(Y)\le z(p-q)+\beta(p+q)\le p.
\]
These are the cut inequalities for the network with source capacities
$g$ on $A$, unit capacities from $A$ to $B$ along $J$, and sink
capacities $g$ on $B$. Integral max-flow min-cut gives the result.
\end{proof}

\begin{lemma}[Integer transfers]\label[lemma]{lem:transfer}
Let $(C_i)_{i\in I}$ partition an edge set, with $I$ finite,
$C_i\subseteq E_i$ and maximum degree of each $C_i$ at most $D$.
Let $m\ge0$, $K\ge2$ and let $q_i$ be integers with
$\sum_i q_i=\sum_i|C_i|$ and $3|q_i-|C_i||\le m$.
For distinct indices write $i\to j$ if
\begin{equation}\label{eq:room}
 |C_i\cap E_j|> m+(8m/K)D.
\end{equation}
Suppose some permutation $\sigma$ of $I$ has the property that for
each $i\ne j$ either $i\to j$ or $i\to\sigma i\to j$. There is a
partition $(Q_i)$ of the same edges with $Q_i\subseteq E_i$,
$|Q_i|=q_i$ and
\[
 |C_i\triangle Q_i|\le m,\qquad
 d_{C_i\triangle Q_i}(x)\le K\quad\text{for all }i,x .
\]
\end{lemma}

\begin{proof}
Start at $Q_i=C_i$. Put $U_i=C_i\triangle Q_i$ and
$\delta_i=q_i-|Q_i|$. Preserve the degree bounds and the invariant
\[
 |U_i|+|\delta_i|+2|\delta_{\sigma^{-1}i}|\le m .
\]
A move along $i\to j$ uses an edge of $C_i\cap E_j$ still in $Q_i$.
Avoid vertices of degree at least $K/2$ in $U_i$ or $U_j$.
Provided $|U_k|\le m$ for all $k$, there are at most $8m/K$ such
vertices, meeting at most $(8m/K)D$ edges of $C_i$. At most $m$
edges of $C_i$ have left $Q_i$, so \eqref{eq:room} supplies the
edge. Moving it to $Q_j$ preserves the degree bound since
$K/2+1\le K$.

If the quotas are unmet, choose $\delta_i<0<\delta_j$.
Send one unit from $i$ to $j$, using two successive moves through
$\sigma i$ if necessary. In the latter case the intermediate part
has room for two changes by the term $2|\delta_i|$ in its invariant.
In particular, after the first move its disagreement is still at most
$m$, and the second move uses an edge originally in $C_{\sigma i}$.
The two endpoint discrepancies each decrease in absolute value by
one. The change in $|U_k|$ is at most
$\ind_{k=i}+\ind_{k=j}+2\ind_{k=\sigma i}$, which proves the invariant
after the transfer. The sum of absolute discrepancies decreases by two
until all quotas hold. This argument also allows signed input quotas,
a convenience when they are defined by a correction.
\end{proof}

%% file: sampling.tex
\section{Sampling without an order threshold}\label{sec:sampling}

We will select vertices or edges using independent coordinates, each
with a finite range. Several indicators may use the same coordinate.
Throughout this section, the integer $d\ge1$ bounds all degrees
under consideration. Put
\[
  D_*=d+1,\qquad \tau=100\log D_*,\qquad \gamma=D_*^{-20}.
\]
A test has support $I$ if the coordinates in $I$ determine its
outcome. Its parameter $t\ge1$ will satisfy
\begin{equation}\label{eq:test}
 \Prob(\text{failure})\le e^{-2t},\qquad
 2\gamma|I|\le t .
\end{equation}

\begin{lemma}\label[lemma]{lem:lll}
Suppose the tests satisfy \eqref{eq:test} and the sum of $e^{-t}$
over the tests using any given coordinate is at most $\gamma$.
If there are $N$ coordinates then all tests pass with probability
at least $\exp(-2\gamma N)$.
\end{lemma}
\begin{proof}
Discard tests with empty support, which always pass.
Join two failures if their supports intersect. With weights
$x=e^{-t}\le1/2$, the product of $1-x$ over the neighbours of
a test on $I$ is at least $\exp(-2\gamma |I|)\ge e^{-t}$.
This is the asymmetric local lemma condition \cite[Lemma~5.1.1]{LLL}.
The same product over all tests is at least $\exp(-2\gamma N)$,
giving the assertion.
\end{proof}

We give details of the bookkeeping for later use. A family of tests
with at most $D_*^{10j}$ tests using each coordinate at rank
$j\ge1$, with $t\ge\tau j$, contributes at most $D_*^{-50}$ per
coordinate by geometric summation. We may combine up to $D_*^{30}$
such families in one experiment. Ordinary local tests below have rank
one. For a test with a large support of size at most $m$ we may take
$t=\tau+m/D_*^{10}$. This accounts for a total over all vertices
or edges in a graph of arbitrary order.

Two estimates will be used repeatedly. If changing coordinate $i$
can change a function by at most $b_i$, the bounded differences
inequality \cite{McD} gives the probability bound in \eqref{eq:test}
for an error $s>0$ whenever
\begin{equation}\label{eq:osc}
 2t\sum b_i^2\le s^2 .
\end{equation}
For completeness, reveal the coordinates in order. Each difference
of the martingale of conditional means has conditional mean zero and
lies in an interval of length at most $b_i$. Its conditional log
moment generating function has second derivative at most $b_i^2/4$,
the variance bound for any law on that interval. Integrating twice
and iterating conditional expectations gives the centred moment
bound $\exp(v^2\sum b_i^2/8)$ at $v\in\R$. Optimizing in the two
tails gives $2\exp(-2s^2/\sum b_i^2)\le e^{-2t}$ under
\eqref{eq:osc}. If all $b_i$ vanish, the function is constant.

For a sum $X$ of independent variables in $[0,2]$, of total mean
$\mu$, we can instead use
\begin{equation}\label{eq:rare}
 \Prob(|X-\mu|\ge s)\le e^{-2t}
 \quad\text{if}\quad 0<\xi\le1,\quad
 0< s,\quad \xi\mu\le s,\quad 24t\le\xi s .
\end{equation}
Indeed, for $|v|\le1/2$, $e^{vx}\le1+vx+v^2x^2$ on $[0,2]$.
Thus $\E e^{v(X-\mu)}\le e^{2v^2\mu}$. Use $v=\pm\xi/4$ and add
the two bounds.

\begin{lemma}[Edge sampling]\label[lemma]{lem:bonds}
Let $J$ have maximum degree at most $d$ and $\bd(J)\ge a>0$.
For $0<p\le1$, retain each edge with probability at least $p$, its indicator
using one coordinate, with at most two edges per coordinate.
If $pa\ge96\tau$, one family of tests as above ensures expansion
at least $pa/2$ in the retained graph.
\end{lemma}
\begin{proof}
For every connected small side $S$ in $J$ of size $j$ require at
least half the mean number of surviving boundary edges. Group
by coordinate and use \eqref{eq:rare} with $\xi=1/2$ and $t=\tau j$.
At most $dj$ coordinates occur. A fixed coordinate gives up to
four possible roots in $S$. A rooted connected set of size $j$ can
be described by a walk of length $2(j-1)$ around a spanning tree,
so the rank bound holds. Adding the inequalities on the components
of any small side proves the claim.
\end{proof}

For uniform samples of a prescribed size, Ferber, Han, Mao and
Vershynin \cite[Theorem~6.2]{FHMV} control the degrees and second
singular value of the induced graph with high probability. Their
starting graph is approximately regular. For independent vertex
sampling, Christoph, Hunter and Sudakov \cite[Theorem~1.5]{CHS}
control vertex expansion with high probability. Both results impose
conditions involving $\log n$. Here we seek enough probability to
combine an edge expansion bound with other local requirements, with
no order dependence in the degree threshold.

A cut with too few
edges will have a small set of vertices whose neighbourhoods locate
the cut with sufficient accuracy. Testing these sets allows blocks
of dependent vertices and unequal sampling probabilities.

\begin{lemma}[Vertex sampling]\label[lemma]{lem:vertices}
Let $J$ on $U$ have degrees in $[a,D]$, with $\bd(J)\ge a>0$ and
$D\le d$. Choose $A\subseteq U$ with inclusion probabilities
$p_x\in[p,q]$, $0<p\le q\le1$. Each indicator uses one coordinate,
at most $B$ indicators per coordinate. Suppose
\begin{gather*}
 \ell\ge\max(1000,\tau,B),\qquad D\ge\ell^{30},\qquad 2B\le a,\\
 D/\ell\le h,\qquad 64hq\le p^2a .
\end{gather*}
Two families of tests as above ensure
\[
  \bd(J[A])\ge h,\qquad
  \tfrac34 m_x\le d_A(x)\le\tfrac54m_x\quad(x\in U),
  \qquad m_x=\sum_{y\sim_J x}p_y ,
\]
where $d_A(x)=|N_J(x)\cap A|$.
\end{lemma}

\begin{proof}
Put $k=\ell^8$. We have $m_x\ge pa\ge64h$.
For the degree tests the sum of squared oscillations is at most
$BD$, and $(pa/4)^2\ge2\tau BD$. Each coordinate occurs in at
most $BD$ such tests.

For the other tests use all nonempty sets $P$ connected in the
third power of $J$. Put $j=|P|$ and define
\[
 K=\{x\in U:6k d_P(x)\ge m_x\},\qquad
 T=\text{a smaller side of }(K,U\setminus K).
\]
Break ties deterministically. Require
\begin{equation}\label{eq:seed}
 |\cut_{J[A]}(K\cap A)|-32h|T\cap A|\ge-2hkj .
\end{equation}
The left side has nonnegative mean. Indeed, at most $B|T|$
boundary edges of $T$ join vertices in a common block, and all
others survive with probability at least $p^2$. Thus the mean is
at least $(p^2(a-B)-32hq)|T|$. Each block has oscillation bounded
by its incidences with boundary edges plus $32h$ times its size
in $T$. The maximum is at most $2BD$ and the sum at most $3D|T|$.
As $pa |T|\le pa|K|\le 6kDj$, the sum of squares is at most
$36BD^3kj/(pa)$. Condition \eqref{eq:osc} for $t=\tau j$
follows from $18\tau BD^3\le h^2kpa$.

If $T=K$, the support uses vertices within distance two of $P$,
at most $D_*^2 j$ vertices. For a fixed coordinate we have at most
$BD_*^2$ choices for a root of $P$. If $T=U\setminus K$ we may
use the whole graph since $|U|\le 2|K|\le2Dj$. There are then
at most $2Dj$ possible roots. In both cases the walk count in the
third power multiplies the root count by at most $D_*^{6(j-1)}$.
This proves the required support and rank bounds, including the
case where the smaller side uses coordinates far from $P$.

Suppose all tests pass, yet $S\subseteq A$ is a smallest nonempty
set with $s=|S|\le|A|/2$ and $|\cut_{J[A]}S|<hs$.
Then $J[S]$ is connected. Removing one vertex gives
\[
 d_S(x)>(d_A(x)-h)/2\ge m_x/3\qquad (x\in S).
\]
We claim there is $P\subseteq S$ with $S\subseteq K$ and
\begin{equation}\label{eq:cost}
 k\sum_{x\in P}(h+d_{A\setminus S}(x))<2hs .
\end{equation}
Select points of $S$ independently at rate $3/(4k)$. At every
vertex $x$ of $S$ with fewer than $m_x/(6k)$ selected neighbours,
add all its neighbours in $S$. The initial mean was at least
$m_x/(4k)$. By \eqref{eq:osc} the probability of a correction at
$x$ is at most $e^{-2\tau}$, since
$2\tau D\le(pa/(12k))^2$. A given point is finally selected with
probability at most $3/(4k)+D e^{-2\tau}\le1/k$. Taking expectations
proves \eqref{eq:cost} since the sum over $S$ is less than $2hs$.
This $P$ dominates $S$. Mapping each vertex of $S\setminus P$ to
a neighbour in $P$ shows that $P$ is connected in the third power.

Write $Z=(A\cap K)\setminus S$. Then
\[
 64h|Z|\le\sum_{x\in Z}m_x
 \le 6k e_J(P,A\setminus S)\le12hs.
\]
It follows that $|\cut_{J[A]}(K\cap A)|<hs+(5/4)12hs=16hs$.
On either choice of $T$ we have $|A\cap T|\ge s-|Z|$.
By \eqref{eq:seed} and \eqref{eq:cost} the same boundary has size at least
$32h(s-|Z|)-4hs\ge22hs$, a contradiction.
\end{proof}

%% file: bisections.tex
\section{Bisections and the first part}\label{sec:bisections}

We start the proof of \cref{prop:near}, assuming \eqref{eq:scale}
and $\bd(G)\ge ud/2$. Fix a maximum cut with sides $A,B$ of sizes
$n/2+\kappa,n/2-\kappa$, where $\kappa\ge0$. Write $H$ for its crossing edges,
$F^*=G\setminus H$, $h_x=d_H(x)$ and $f_x=d-h_x$. Switching the
vertices of any set changes the cut by the number of internal edges
on its boundary minus the number of crossing ones. Hence
\begin{equation}\label{eq:max}
 \bd(H)\ge ud/4,\qquad h_x\ge d/2,\qquad
 |F^*[A]|-|F^*[B]|=\kappa d .
\end{equation}
The last identity follows by summing degrees. In particular both
sides have at least $d/2$ vertices.

We shall construct regular bipartite parts indexed by $0,1,\ldots,L$.
The parameters and degrees are
\begin{equation}\label{eq:parts}
 L=R^{320},\quad P=d/L,\quad r=\floor{(1-u)P},\quad
 r_0=d-Lr,\quad c=r_0/d .
\end{equation}
Part zero has degree $r_0$ and all other parts have degree
$r=(1-c)P$. We have $u\le c\le2u$. We call indices $1,\ldots,L$
ordinary. Part zero will receive some internal edges now and its
remaining edges at the end of the construction.

\subsection{Rows of signs}
Represent a bisection by signs $b(x)\in\{+1,-1\}$, with $+1$
meaning that $x$ keeps its side in $(A,B)$. Write $A_b^v$ and
$B_b^v$ for the sets of sign $v$ within $A$ and $B$. The new first
side is $A_b^+\cup B_b^-$. In any bisection of this form,
\begin{equation}\label{eq:class}
 |A_b^v|-|B_b^v|=\kappa\qquad (v=\pm1).
\end{equation}
An edge crosses this bisection precisely when its signs agree on
$H$, or disagree on $F^*$. We call it eligible in this row.

For target probabilities $p_x\in[u/4,1-u/4]$ of keeping the side,
assume
\begin{equation}\label{eq:mean}
 \sum_{x\in A}p_x+\sum_{x\in B}(1-p_x)=n/2 .
\end{equation}
We use the following distribution on bisections. Set
\[
  B_0=R^{480},\qquad \eta=R^{-150},\qquad
  \epsilon=R^{-128},\qquad \rho=R^{-122}.
\]
Partition each side into blocks of size between $B_0$ and $2B_0$.
This is possible by merging a short last block with its predecessor.
Let $q_x=p_x$ on $A$ and $q_x=1-p_x$ on $B$. Round the sums of
$q_x$ in each block to integers within one, preserving their total
by rounding up the required number of terms. Fix the quotas and the
rule for filling each block before sampling. The rule uses only the
responses in that block.

In a block of size $m$, give $x$ independent responses first, second
or free with probabilities $q_x-\eta,1-q_x-\eta,2\eta$. Fill the
free places to meet the rounded quota of first sides. If impossible,
use a fixed set of the required size. For each of the two forced
counts, the gap from its mean to its capacity is at least $\eta m/2$.
Use \eqref{eq:osc} for each count with
$t=\eta^2m/8\ge1/\eta$, since $\eta^3m\ge8$. The fallback has
probability at most $2\eta$. Consequently each sign probability differs from
its target by at most $3\eta$. For two distinct vertices in a block,
requiring both responses to be forced gives a lower bound, and
excluding both contrary responses gives an upper bound, allowing for
the fallback in each. The joint probability differs from the target
product by at most $6\eta$, also valid for different blocks by
independence. Use independent copies for different rows. Each
block in each row is one coordinate.

\subsection{Estimates for rows}\label{sec:rowtests}
We record the details that permit simultaneous choices. An ideal
mean below uses independent target signs at the indicated vertices
and rows. For a star with centre $x$, a fixed sign at $x$ is a
parameter in the summands. We test every possible value of that
parameter before looking at the actual sign.

Consider functions with values in $[0,R^4]$ of the signs at one or
two vertices in one or two distinct rows. Their true and ideal means
differ by at most $192\eta R^4$, by summing over at most sixteen
patterns. For a sum of at most $N$ terms with at most $F$ terms
per coordinate, the sum of squared oscillations is at most
$4R^8 FN$. Thus an error of $\epsilon N$ from the ideal mean is
available if
\begin{equation}\label{eq:range}
  R^{300}F\le N,\qquad F\le d^3 .
\end{equation}
Indeed, use \eqref{eq:osc} with $t=\tau+4N/D_*^{10}$ and error
$R^{-130}N$. Dividing the left side of \eqref{eq:osc} by
$R^{-260}N^2$ gives a ratio at most
\[
 8R^{268}\tau F/N+32R^{268}F/D_*^{10}
 \le 8R^{-31}+32R^{268}/d^7<1 .
\]
This holds however large $N$ is. Add the error of the means.
This covers sums on
neighbours at scale $N=d$ with $F=4B_0$, vertex counts at scale
$n$, sums on edges at scale $nd$ with $F=4B_0d$, and a fixed edge
summed over the $L$ ordinary rows with $F=1$ for one term per row.

A graph of $N\ge R^{4000}$ internal edges on one side will be
called large. For sums on such a graph we need accuracy at scale
$N$. Mark as heavy all vertices of degree at least $N/R^{900}$
in this graph. There are at most $2R^{900}$ of them. On the edges
between light vertices use \eqref{eq:range} with
$F=4B_0\min(d,N/R^{900})$. For each heavy vertex $x$, test its
star to light neighbours with each possible sign pattern at the
centre fixed. Use $F=4B_0$ and scale the error by its full degree,
which is at least $R^{3100}$. These scales sum to at most $2N$.
The edges between heavy vertices have total weight at most
$4R^{1804}\le\epsilon N$. In particular, if the ideal means on
light edges and on stars with fixed centres all lie in $[l,h]$
within $[0,R^4]$, the total lies in
\begin{equation}\label{eq:heavy}
 [(l-4\epsilon)N,(h+4\epsilon)N] .
\end{equation}

All row tests below fit the budget of \cref{lem:lll}. To detail the
incidences, for a fixed choice of rows and function a block occurs
in at most $4B_0d$ star tests or fixed-edge tests, since one of its
vertices must meet the star or edge. There are at most $1+8R^{900}$
tests in \eqref{eq:heavy} per function and side. The choices of row
indices number at most $(L+1)^2$, and the extra functions used below
involve at most four signs. Even allowing $10^4$ functions per choice
and $R^{8000}$ special pairs of edges, there are fewer than $D_*^{10}$
rank-one tests per coordinate. We add the two families from
\cref{lem:vertices} for each required induced graph separately.

\subsection{The initial row}
Choose a row $b_0$ with target $p_x=1/2$. Let $J$ consist of the
edges of $H$ with equal signs in this row, and put $D=H\setminus J$.
For $C=A,B$ write $M_C=|F^*[C]|$ and let $T_C$ be the eligible
edges of $F^*[C]$. We can require
\begin{align}
 |d_J(x)-h_x/2|&\le\rho d,\qquad
 |d_{T_C}(x)-d_{F^*[C]}(x)/2|\le\rho d,\label{eq:zerodeg}\\
 \big||T_C|-M_C/2\big|&\le\rho M_C
       \qquad(M_C\ge R^{4000}).\label{eq:zerosize}
\end{align}
Indeed, every relevant indicator has ideal mean $1/2$, even with a
fixed sign at the centre. Also $|A_{b_0}^+|\ge n/5$ by the vertex
count. Thus the set
\begin{equation}\label{eq:bridge}
  E_* = H[A_{b_0}^+,B_{b_0}^-]\subseteq D
  \qquad\text{satisfies}\qquad |E_*|\ge nd/25 ,
\end{equation}
where we use $H[X,Y]$ for edges between disjoint sets.
For both signs require $H$ induced on that sign class to have
expansion at least $d/R^6$. Apply \cref{lem:vertices} with
$D$ there equal to $d$, $\ell=R^{481}$, lower probability $u/8$,
upper probability one and input expansion $d/R^2$ from
\eqref{eq:max}. The same parameters take input expansion $d/R^6$
to $d/R^{10}$ when we restrict again using an ordinary row.
In each case singleton cuts supply the minimum degree bound on a
support of size at least two. A smaller support requires no test.

\subsection{The internal edges of part zero}
Set $q_B=\floor{cM_B}$ if $M_B\ge R^{4000}$ and $q_B=0$
otherwise. Put $q_A=q_B+\kappa r_0$. A small side has quota zero, since
$M_A< R^{4000}$ forces $\kappa=0$. On a large side
$|q_C-cM_C|\le\rho M_C$. This follows by cancellation of
$c(M_A-M_B)=\kappa r_0$ when both are large, and by $M_A\ge d$
if only $A$ is large.

Select $Z_C\subseteq T_C$ of size $q_C$ so that
\begin{equation}\label{eq:zeroZ}
  |d_{Z_C}(x)-c d_{F^*[C]}(x)|\le 2R^{-102}d .
\end{equation}
For a small side the empty set works. For a large side sample each
edge of $T_C$ independently at rate $2c$. Require the size and
degrees to be within $\rho M_C$ and $\rho d$ of their means.
Here and in subsequent independent assignments we use
\eqref{eq:osc} at scale $N\ge R^{4000}$, with at most $N$ indicators,
each on a separate coordinate. Even error $R^{-420}N$ suffices for
$t=\tau+N/D_*^{10}$. A degree test uses scale $d$ and each edge
meets two stars. These tests therefore fit \cref{lem:lll}.
By \eqref{eq:zerodeg} and \eqref{eq:zerosize}, the size is within $3\rho M_C$
of $q_C$ and the degrees within $2\rho d$ of the targets.
Both the selected and unselected parts of $T_C$ have size at least
$uM_C/2$. Apply \cref{lem:transfer} to these two parts, both allowed
on all of $T_C$, with
\[
 m=R^{-116}M_C,\qquad K=R^{-102}d,\qquad D_{\max}=d .
\]
Indeed $9\rho\le R^{-116}$ and $R^{-116}+8R^{-14}<u/2$.
This proves \eqref{eq:zeroZ}. Put
\begin{equation}\label{eq:resid}
 Z=Z_A\cup Z_B,\quad F=F^*\setminus Z,\quad
 X=F[A],\quad Y=F[B],\qquad |X|-|Y|=\kappa Lr .
\end{equation}

%% file: weights.tex
\section{Biases and weights}\label{sec:weights}

We next choose all $L$ ordinary rows. They serve two purposes.
Each row must accommodate degree $r$ at every vertex after we
move some of $J$ to part zero. We also want most edges of $H$
to have many nearly equally likely labels when $|F^*|$ is small.

Mark the heavy vertices anew in each of $X,Y$ that is large,
using its own size as in \cref{sec:rowtests}. Write $U$ for their
union, of size at most $4R^{900}$. Put $s=1-u$ and
\[
 t_{xy}=s(\ind_U(x)-\ind_U(y))\quad (xy\in F),
 \qquad T_x=\sum_{y\sim_F x} t_{xy}.
\]
Define the sign probabilities by
\begin{equation}\label{eq:bias}
 d(2p_x-1)=s h_x+T_x/(1-c).
\end{equation}
Antisymmetry gives $\sum_{x\in C}T_x=0$ on each of $C=A,B$.
The two side sums of $h_x$ are equal, proving \eqref{eq:mean}.
By \eqref{eq:zeroZ}, writing $g_x=d_F(x)$, we have
\[
 |g_x-(1-c)f_x|\le2R^{-102}d,\qquad
 |T_x|\le s g_x .
\]
Thus $|T_x|/(1-c)\le s f_x+4R^{-102}d$. If $x\in U$ then
$0\le s g_x-T_x\le |U|$ by simplicity. In particular
\begin{align}
 &u/4\le p_x\le1-u/4,\qquad 1-p_x\le u+2f_x/d,\label{eq:margin}\\
 &|p_x-(1-u/2)|\le3R^{-102}\qquad (x\in U).\label{eq:heavybias}
\end{align}

Write $p_x(+)=p_x$, $p_x(-)=1-p_x$. Extend $t_{xy}$ to $H$
by $t_{xy}=s$ in either order. For row $i$ and an eligible edge
$xy\in F\cup H$ with signs $v=b_i(x)$, $w=b_i(y)$ put
\begin{equation}\label{eq:weight}
 W_i(xy)=\frac{1+v t_{xy}}{2p_x(v)p_y(w)} ,
\end{equation}
and give ineligible edges weight zero. This is symmetric since
$v=w$ on eligible edges of $H$, while on eligible edges of $F$
both $v$ and $t_{xy}$ change sign on reversal. Positive weights
lie in $[u/2,16R^2]$. With ideal signs and $v$ fixed, the mean is
$(1+v t_{xy})/(2p_x(v))$. Averaging also over $v$ gives one.
For an edge of $H$ its weight restricted to two negative signs
has ideal mean $u/2$. For an internal edge from a heavy vertex $x$
to a light one, the fixed-sign mean is within $12R^{-101}$ of
one by \eqref{eq:heavybias}. The term $T_x$ in \eqref{eq:bias}
is what permits this last estimate.

For a set of edges $C$ write $W_i(C)=\sum_{e\in C}W_i(e)$ and
$W_i(C,x)$ for the sum on its edges through $x$. Put $z=1-2c$.
We now list the conditions imposed on the rows.

\begin{lemma}\label[lemma]{lem:matrix}
There are bisections $b_1,\ldots,b_L$ such that the following hold.
\begin{enumerate}
\item For every $e\in F\cup H$, $S_e=\sum_i W_i(e)$ differs from
$L$ by at most $\epsilon L$. For $e\in H$ the sum restricted to
two negative signs differs from $uL/2$ by at most $\epsilon L$.
\item For every $i,x$,
\begin{equation}\label{eq:load}
 \left| W_i(F,x)+W_i(D,x)+zW_i(J,x)-(1-c)d\right|\le R^{-100}d .
\end{equation}
\item In a large side $C\in\{X,Y\}$ of size $N$ we have
$|W_i(C)-N|\le R^{-100}N$. For distinct $i,j$ at least
$R^{-5}N$ edges are eligible in both. If both sides are small,
every pair of edges, one in each side, has a common eligible row.
\item For $i\ne j$ and $v,w\in\{\pm1\}$, at least $R^{-6}nd$
edges of $E_*$ have sign $v$ at both ends in row $i$ and sign $w$
at both ends in row $j$.
\item On each cell
\[
 S_{i,\sigma,v}=\{x:b_0(x)=\sigma,\ b_i(x)=v\}
\]
the induced graph of $H$ has expansion at least $d/R^{10}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the experiments of \cref{sec:bisections}, with the targets in
\eqref{eq:bias}. The first condition is the fixed-edge estimate of
\cref{sec:rowtests}. For the second, put $j_x=d_J(x)$ and
\[
 e_x=h_x-j_x+zj_x-(1-c)h_x=-2c(j_x-h_x/2).
\]
We have $|e_x|\le\rho d$. Fix sign $v$ at $x$. The ideal mean of
the weighted sum in \eqref{eq:load}, multiplied by $2p_x(v)$,
is
\[
 g_x+vT_x+(1+vs)((1-c)h_x+e_x).
\]
Subtracting $2p_x(v)(1-c)d$ leaves
$g_x-(1-c)f_x+(1+vs)e_x$ by \eqref{eq:bias}. Its absolute value
is at most $4R^{-102}d$. Dividing by $2p_x(v)\ge u/2$ and adding
three star errors of size $\epsilon d$ proves \eqref{eq:load}.

The large-side weight bound follows from \eqref{eq:heavy} and
the fixed-sign mean estimate after \eqref{eq:weight}. For double
eligibility in rows $i,j$, each two-sign pattern at a vertex has
ideal probability at least $u^2/16$. An internal edge needs opposite
patterns. The ideal probability is at least $u^4/256$, also a
lower bound with one pattern fixed. Apply \eqref{eq:heavy} again.
For the fourth condition prescribe the same pattern at both ends
of an edge of $E_*$. Its ideal probability is at least $u^4/256$.
Use \eqref{eq:bridge} and the error $\epsilon nd$.

When both sides are small there are at most $R^{8000}$ special
pairs. In one row, for either edge, a specified ordering of
opposite signs has true probability at least $u^2/16-6\eta\ge
u^2/32$. The two edges use disjoint blocks. Thus a pair succeeds
with probability at least $u^4/1024$ per row. By independence of
rows and \eqref{eq:osc}, requiring at least one success has the
rank-one bound. Here we group the responses by row for concentration,
so $2\tau L\le (R^{-130}L)^2$. For \cref{lem:lll} we keep the
original support of at most $4L$ coordinates.
Finally apply the second vertex restriction described after
\eqref{eq:bridge}. The incidence bounds of \cref{sec:rowtests}
and \cref{lem:lll} allow us to fix the rows simultaneously.
\end{proof}

%% file: assignments.tex
\section{Assigning edges to rows}\label{sec:assign}

Fix the rows from \cref{lem:matrix}. For each edge $e$ under
consideration, independently give it label
$i$ with probability
\[
  \pi_i(e)=W_i(e)/S_e .
\]
This label is eligible with probability one.
By \cref{lem:matrix} and the weight bounds, positive probabilities
lie between $u/(4L)$ and $32R^2/L$, and
\begin{equation}\label{eq:law}
 \left|\pi_i(e)-W_i(e)/L\right|\le R^{-100}/L,\qquad
 \pi_i(e)\le (1+u)W_i(e)/L .
\end{equation}
On a fixed subset of at most $N$ edges, $N\ge R^{4000}$, the number
receiving label $i$ is within $2R^{-100}N/L$ of the total weight
divided by $L$, by the independent tests after \eqref{eq:zeroZ}
and $R^{-420}=R^{-100}/L$. On an eligible subset of size at least
$R^{-6}N$ this guarantees at least $R^{-8}N/L$ edges with that
label, using the lower bound on $\pi_i$ and the sampling error
$R^{-100}N/L$. On a star use $N=d$, so the maximum degree in each
label is at most $R^4P$. We use these tests on stars, entire sides
and intersections of eligibility sets for two rows. For fixed
rows a coordinate meets at most two stars and a bounded number
of other tests, so all $O(L^2)$ choices fit \cref{lem:lll}.

\begin{lemma}\label[lemma]{lem:assign}
There is a partition of $F$ into eligible parts $U_i$ with
\[
 |X\cap U_i|-|Y\cap U_i|=\kappa r,\qquad
 |d_{U_i}(x)-W_i(F,x)/L|\le 2R^{-60}P .
\]
\end{lemma}
\begin{proof}
On a large side of size $N$, we may prescribe any integer quotas
of sum $N$ within $R^{-100}N/L$ of $N/L$. Indeed, take a successful
assignment as above. Its sizes differ from the quotas by at most
$4R^{-100}N/L$ by \cref{lem:matrix}. For every $i\ne j$ at least
$R^{-8}N/L$ edges of label $i$ are eligible for $j$. Thus we have
direct transfers in \cref{lem:transfer} with
\[
 m=R^{-82}N/L,\qquad K=R^{-60}P,\qquad D_{\max}=R^4P ,
\]
since $R^{-82}+8R^{-18}<R^{-8}$. This gives the stated degree
accuracy. On a small side the degree bound is automatic for any
eligible assignment, since its size is below $R^{4000}$ and
$W_i(e)/L\le1$. A vertex meets edges from only one side.

If $Y$ is large, distribute its quotas as evenly as possible, using
the floor and ceiling of $|Y|/L$. Add $\kappa r$ to each to obtain the
quotas on $X$. By \eqref{eq:resid} the errors are at most one on
both sides. If only $X$ is large, put each edge of $Y$ in any
eligible row, available since $S_e>0$. Again add $\kappa r$ to these
sizes. Here $\kappa\ge1$ and $|X|\ge Lr\ge d/2$, so the error is at
most $|Y|<R^{4000}\le R^{-100}|X|/L$. If both are small, $\kappa=0$
and $|X|=|Y|$. Match the two edge sets by any bijection and use
a common eligible row for each pair by \cref{lem:matrix}.
\end{proof}

Fix these $U_i$. Now sample labels only on $H$, keeping the full
set of successful words for counting. Write $P_i$ for the edges of
label $i$, $D_i=D\cap P_i$, $J_i=J\cap P_i$ and put
\[
 g_i(x)=r-d_{U_i}(x)-d_{D_i}(x) .
\]
Our aim is to realize these demands inside the cells of
\cref{lem:matrix}, after adjusting the assignment on $E_*$.

\begin{lemma}\label[lemma]{lem:words}
With probability at least $\exp(-2\gamma|H|)$ the labels are eligible
and the following conditions hold.
\begin{enumerate}
\item Each $P_i$ has maximum degree at most $R^4P$, and
$|g_i(x)-z d_{J_i}(x)|\le4R^{-60}P$ for all $i,x$.
\item On $S_{i,\sigma,v}$ the induced graph of $J_i$ has expansion
at least $R^{-30}P$.
\item For $i\ne j$ and signs $v,w$, at least $R^{-8}nP$ edges of
$E_*\cap P_i$ have both ends of sign $v$ in row $i$ and of sign
$w$ in row $j$.
\item At most $2u|H|$ edges have two negative signs in their
assigned row.
\end{enumerate}
\end{lemma}
\begin{proof}
Test all stars of $H,D,J$. The first condition follows from
\eqref{eq:load}, \cref{lem:assign} and the two degree errors for
$D,J$, since $r=(1-c)P$. The third follows from the fourth part of
\cref{lem:matrix}, with $N=nd$. For the second, on each cell all
edges of $H$ belong to $J$ and are eligible for row $i$. Use
\cref{lem:bonds} on its induced graph, with $p=u/(4L)$ and
$a=d/R^{10}$. Then $pa\ge96\tau$ and $pa/2\ge R^{-30}P$.
For the fourth condition the probability per edge is at most
$(u/2+\epsilon)/(1-\epsilon)\le u$ by the first part of
\cref{lem:matrix}. Use the size test with $N=|H|\ge nd/4$.
There are $4L$ expansion families and the other tests satisfy the
incidence bounds above. Apply \cref{lem:lll} to the $|H|$ coordinates.
\end{proof}

%% file: closing.tex
\section{Balancing the cells}\label{sec:closing}

Fix a successful word of \cref{lem:words}. Inside a cell, $J_i$
is bipartite between the old sides $A,B$. Before applying
\cref{lem:flow} we need equality of demand sums on these two sides.
For a function $g$ put
\[
 \Delta_S(g)=\sum_{x\in S\cap A}g(x)-\sum_{x\in S\cap B}g(x),
 \qquad
 \delta_{iv}=\Delta_{S_{i,+,v}}(g_i).
\]
Since $J_i$ has no edges leaving any of its four cells, the signed
sum of $d_{J_i}$ on a cell is zero. Thus
\begin{equation}\label{eq:delta}
 |\delta_{iv}|\le4R^{-60}nP,\qquad
 \Delta_{S_{i,-,v}}(g_i)=-\delta_{iv},\qquad
 \sum_{i,v}\delta_{iv}=0 .
\end{equation}
For the second identity sum on $b_i=v$. The constant $r$ contributes
$\kappa r$ by \eqref{eq:class}, and $d_{U_i}$ contributes $\kappa r$ by
\cref{lem:assign}, as each edge has one end of each sign. The
contribution of $d_{D_i}$ is zero. This argument works after any
eligible reassignment of $D$. For the last identity sum first over
$i$. At each vertex,
\[
 \sum_i g_i = Lr-d_F-d_D=d_J-r_0+d_Z .
\]
On $b_0=+$ the signed sums of these three terms are $0,-\kappa r_0,\kappa r_0$,
respectively, by the choice of $Z$.

Only edges of $E_*$ from \eqref{eq:bridge} will change labels.
They are oriented here from $A$ to $B$, hence from sign $+$ to sign
$-$ of $b_0$. Index positions by $(i,v)$ and let
\[
 E_{iv}=\{xy\in E_*: b_i(x)=b_i(y)=v\},\qquad
 C_{iv}=E_{iv}\cap P_i .
\]
The $C_{iv}$ partition $E_*$. For an eligible repartition $W_{iv}$
write $D'_i$ for the updated $D_i$. Each edge assigned to $(i,v)$
contributes one to the signed degree sum on $S_{i,+,v}$, through its
end in $A$. Consequently
\[
 \Delta_{S_{i,+,v}}(r-d_{U_i}-d_{D'_i})
    =\delta_{iv}+|C_{iv}|-|W_{iv}|.
\]
We seek quotas $|C_{iv}|+\delta_{iv}$, whose sum is correct by
\eqref{eq:delta}.

Apply \cref{lem:transfer} with
\[
 m=R^{-52}nP,\qquad K=R^{-32}P,\qquad D_{\max}=R^4P .
\]
We have $3|\delta_{iv}|\le m$. For different rows the intersections
in \eqref{eq:room} have size at least $R^{-8}nP$ by
\cref{lem:words}, and $R^{-52}+8R^{-16}<R^{-8}$.
Cyclically shifting the row while keeping the sign supplies the
two-step route between the two signs of the same row. The new
demands $\widehat g_i=r-d_{U_i}-d_{D'_i}$ are balanced on all
cells by the second identity in \eqref{eq:delta}. Only two positions
per row changed, so
\begin{equation}\label{eq:finalflow}
 |D_i\setminus D'_i|\le2m,\qquad
 |\widehat g_i(x)-z d_{J_i}(x)|\le(4R^{-60}+2R^{-32})P
 \le uR^{-30}P .
\end{equation}

For comparison, here are the three uses of \cref{lem:transfer}.
In each row, divide both sides of \eqref{eq:room} by the scale
in the second column. The third column bounds the cost on the
right and the fourth gives the supply on each required arc.
\[
\begin{array}{lccc}
 \toprule
 \text{Edges adjusted} & \text{Scale} & \text{Cost at most} & \text{Supply at least}\\
 \midrule
 \text{Part zero} & M_C & R^{-116}+8R^{-14} & u/2\\
 \text{Internal edges} & N/L & R^{-82}+8R^{-18} & R^{-8}\\
 E_* & nP & R^{-52}+8R^{-16} & R^{-8}\\
 \bottomrule
\end{array}
\]

As $u\le z\le1-u$, we may apply \cref{lem:flow} with $\beta=u$
to $J_i$ on each cell by \cref{lem:words}. The four resulting
subgraphs form $K_i\subseteq J_i$ with degrees $\widehat g_i$.
The parts $Q_i=U_i\cup D'_i\cup K_i$ are disjoint, $r$-regular
and bipartite across their respective bisections. The leftover
$Q_0$ is $r_0$-regular and contained in $Z\cup J$, hence bipartite
across the initial bisection. This proves existence by
\cref{lem:count}. We also have
\begin{equation}\label{eq:distance}
 \sum_{i=1}^L |P_i\setminus Q_i|
 \le 2Lm+|Q_0|=2R^{-52}nd+nr_0/2\le6uM ,
\end{equation}
since the discarded edges of $J_i$ lie in $Q_0$ and are disjoint.

%% file: entropy.tex
\section{Counting near a bipartite graph}\label{sec:entropy}

Suppose now that some cut misses at most $uM$ edges. Then
$|F^*|\le uM$ by maximality. We show that the words in
\cref{lem:words} give enough distinct partitions to compensate for
the factor $(L+1)^{-M}$ in \cref{lem:count}.

Write $\ell=\log(d+1)$. By \eqref{eq:margin},
\[
 \sum_x (1-p_x)\le un+4|F^*|/d\le3un,\qquad
 -\log p_x\le 2(1-p_x)\ell .
\]
For the latter bound, use $\log(1/p_x)\le 1/p_x-1$ if $p_x\ge1/2$
and $1/p_x\le4R\le d+1$ otherwise. On an edge $xy\in H$ assigned
two positive signs, $\log W_i(xy)\le-\log p_x-\log p_y$ by
\eqref{eq:weight}. The sum of these costs is at most
$2d\ell\sum_x(1-p_x)\le12uM\ell$. For the at most $2uM$ edges
with two negative signs we use $\log W_i(xy)\le\log(16R^2)\le\ell$.
By \eqref{eq:law}, the logarithm of the probability of any
successful word of positive probability is at most
\[
  -|H|\log L+u|H|+14uM\ell
  \le -M\log L+16uM\ell .
\]
The total success probability is at least
$\exp(-2\gamma|H|)\ge\exp(-2uM\ell)$. Hence the number of such
words is at least $\exp(M\log L-18uM\ell)$.

Read any resulting partition $(Q_i)_{i=0}^L$ as a word on $H$,
using its part labels. By \eqref{eq:distance} all initial words
giving this partition lie within distance $6uM$ of it.
\Cref{lem:hamming} bounds their number by $\exp(13uM\ell)$.
Thus there are at least $\exp(M\log L-31uM\ell)$ distinct
partitions with the degrees in \eqref{eq:parts}. Applying
\cref{lem:count} and using $\log(L+1)-\log L\le 1/L\le u$, we
obtain
\[
 M^{-1}\log\Col(G)\ge\log d-2-32u\log(d+1).
\]
This completes the proof of \cref{prop:near}.

%% file: double.tex
\section{A regular reserve away from the bipartite case}\label{sec:double}

We now turn to \cref{prop:far}. The ingredients are a regular
subgraph reserved for completing partial colour classes, a count of
partial colourings and a bound on how many of them can give the same
factorization. We construct the reserve before choosing any colours.

For a graph $J$ on $U$ its bipartite double cover $\dbl J$ has
vertices $(x,i)\in U\times\{0,1\}$. An edge $xy$ lifts to
$(x,0)(y,1)$ and $(y,0)(x,1)$. Expansion of $\dbl J$ passes to
$J$ by lifting both sides of any cut. Also, choosing one copy per
vertex gives an induced graph isomorphic to the cut of $J$ between
vertices making different choices. Removing at most $q$ incident
edges per vertex decreases expansion by at most $q$, both in $J$
and in its double cover, by counting from a smaller side.

\newpage
\begin{lemma}\label[lemma]{lem:double}
Suppose $0<u\le1$, $\bd(G)\ge ud/2$ and every cut leaves more
than $uM$ internal edges. Then $\bd(\dbl G)\ge u^2d/8$.
\end{lemma}
\begin{proof}
A small side of a cut in $\dbl G$ has slices $X,Y$ of total size
$m\le n$. Write $I=X\cap Y$, $W=X\cup Y$, $q=|I|+n-|W|$ and
let $B$ be the size of its boundary. We have
\[
 |\cut_G I|+|\cut_G W|\le B,\qquad
 2|G\setminus\cut_G X|\le B+2dq.
\]
The first inequality holds per edge by comparing the difference
of the endpoint multiplicities $\ind_X+\ind_Y$ with the two
differences across the lifted edges. For the second, away from
$I\cup(V\setminus W)$ both ends have multiplicity one, and an edge
internal to the cut of $X$ contributes both lifts to the boundary.
At most $dq$ edges have an exceptional end.

If $|W|\le n/2$, the first inequality gives $B\ge udm/2$.
Otherwise $|I|\le n/2$ gives $B\ge udq/2$. Now
$und\le B+2dq$, so $u^2dm\le uB+4B\le5B$.
\end{proof}

We give two consequences of the sampling lemmas. In the first,
suppose the double cover of a graph of even order has expansion
at least $a$ and its degrees are in $[Q-\epsilon,Q+\epsilon]$.
Assume
\begin{equation}\label{eq:splitcond}
\begin{gathered}
  8\le a\le Q/2,\quad 0<\epsilon\le Q/2,\quad
  2Q\le d,\quad 16\tau Q\le\epsilon^2,\\
 \ell\ge\max(1000,\tau),\qquad \ell^{30}\le Q,\qquad
  256Q\le\ell a .
\end{gathered}
\end{equation}
There is a bisection whose cut has expansion at least $a/128$
and crossing degrees within $\epsilon$ of half the original degrees.
Moreover the two sums of original degrees differ by at most
$2\epsilon$.

To see this, order vertices by degree, pair consecutive vertices
and independently put one random member of each pair on each side.
The sum of degree differences within pairs is at most the degree
range, proving the last assertion for every outcome. Choose copy
zero on the first side and copy one on the second. Use
\cref{lem:vertices} on the double cover with $D=2Q$, $B=4$,
$p=q=1/2$ and $h=a/128$. For every copy also test the number
of its selected neighbours to error $\epsilon$, using
\eqref{eq:osc} with sum of squares at most $8Q$. Each coordinate
meets at most $4d$ such tests. Project the selected copies to obtain
the desired bisection.

For the second observation, start with a graph of maximum degree
at most $d$ whose double cover has expansion at least $b'>0$.
Retain edges independently at rate $0<\theta\le1$, with every
expected degree at most $2Q$. If
\begin{equation}\label{eq:thin}
 96\tau\le\theta b',\qquad 0<\delta\le2Q,\qquad
 48\tau Q\le\delta^2,
\end{equation}
two families of tests give expansion at least $\theta b'/2$ in
the new double cover and degree errors at most $\delta$ from
the means. Indeed, apply \cref{lem:bonds} to the two lifts with
their common decision and use \eqref{eq:rare} with
$\xi=\delta/(2Q)$ on stars.

\begin{lemma}\label[lemma]{lem:reserve}
Suppose $x\ge10^5$, $x^{20000}\le d$ and $\tau\le x$.
Assume the hypotheses of \cref{lem:double} for $u=1/x$. Put
\[
  Q=d/x^2,\qquad z=x^{-4},\qquad s=\floor{Q-zQ/2}.
\]
There is a spanning $s$-regular subgraph $R$ with
$\bd(\dbl R)\ge s/x^4$.
\end{lemma}
\begin{proof}
Put $a=Q/x^3$ and $\epsilon=Q/x^{10}$. Sample the edges of $G$
at rate $x^{-2}$. By \cref{lem:double} and \eqref{eq:thin} with
$b'=d/(8x^2)$ and $\delta=\epsilon$, we may obtain a graph $S$
with degrees in $[Q-\epsilon,Q+\epsilon]$ and double cover
expansion at least $Q/(16x^2)\ge a$. Here $Q\ge x^{19998}$, so
\eqref{eq:thin} and \eqref{eq:splitcond} with $\ell=x^{10}$ hold.

Take the bisection above with cut $J$. Its side sums of degrees
differ by at most $2\epsilon$, so its internal edge counts differ
by at most $\epsilon$. Delete this excess from the larger count,
leaving a graph $S'$ with equal side sums and the same cut.
We seek to remove a subgraph of $J$ with degrees
$g(y)=d_{S'}(y)-s$. These demands have equal side sums and
\[
 |g(y)-z d_J(y)|\le 2\epsilon+1+3z\epsilon/2
 \le 5\epsilon\le za/128 .
\]
Here the one accounts for the floor in $s$. Apply \cref{lem:flow}
with $\beta=z$. The remaining graph $R$ is $s$-regular. At most
$Q+\epsilon-s\le a/2$ edges per vertex have been lost from $S$,
so the expansion in its double cover is at least $a/2\ge s/x^4$.
\end{proof}

%% file: partial.tex
\section{Counting partial colourings}\label{sec:partial}

The following estimate is independent of expansion. Its two local
bounds serve different purposes. Each vertex needs few new colours,
and even for a fixed colour each neighbourhood must meet few vertices
missing that colour.

\begin{lemma}\label[lemma]{lem:partial}
Let $G$ be $d$-regular and $H\subseteq G$ spanning and $D$-regular
with $d/2\le D\le d$. Set $c_0=1/400$ and $v=d^{-c_0}$.
For large $d$ there are at least
\[
  \exp\{(nD/2)(\log D-2-v)\}
\]
ordered families $(M_i)_{i=1}^D$ of pairwise edge-disjoint matchings
in $H$ such that
\begin{enumerate}
\item each vertex is missed by at most $vd$ matchings,
\item for every vertex $y$ and every $i$, at most $vd$ vertices of
$N_G(y)$ are missed by $M_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $m=nD/2$. There are $3m$ cells, one for each edge of $H$
and one for each vertex-colour pair. A block for an edge $xy$
and colour $i$ consists of the edge cell, $(x,i)$ and $(y,i)$.
Every cell is in $D$ blocks, and two distinct cells share at most
one block. Disjoint blocks encode a partial colouring injectively.
We choose them in small rounds, insisting on no collision within a
round. We will count the outputs by a weighted recursion to account
for different orders of selection.

\smallgap\textit{Tests.}
A singleton test is a list of cells, each viewed as a term of
size one. Use the incident edges in $H$ at each vertex, the colours
at each vertex, and the cells $(x,i)$ for $x\in N_G(y)$ at each
fixed $y,i$. Repeat the first two kinds $d$ times apiece. Every
cell now occurs in exactly $2d$ singleton tests. Add a pair test
centred at each cell, whose terms are the blocks through that cell
with the centre deleted. Each test has between $d/2$ and $d$
terms of a common size $j\in\{1,2\}$, disjoint within the test.
A cell occurs in at most $5d$ tests altogether, since its possible
pair-test centres lie in blocks through it.

\smallgap\textit{The maintained estimates.}
Put $\alpha=d^{-1/200}\le10^{-4}$ and $h=\alpha^{60}$.
Start at $z=1$ and replace $z$ by $z'=z e^{-h}$ in each round,
stopping at the first $z\le2\alpha$. Thus $z\ge\alpha$ throughout.
A state is a set $P$ of disjoint blocks. A cell is live if untouched
by $P$, and a term or block is live when all its cells are live.
With $\delta=\alpha^{16}/z^{12}\le\alpha^4$, require in each test
of $s$ terms that the live count $F$ satisfy
\begin{equation}\label{eq:inv}
  |F-s z^j|\le\delta z^j d .
\end{equation}
This holds initially. The pair test at a live cell gives its live
degree within $2\delta Dz^2$ of $Dz^2$. We maintain the test even
for a dead centre. Write $U=m-|P|$ and let $N$ be the number of
live blocks. Summing the singleton tests over the $3U$ live cells,
then summing the live degrees, gives
\begin{equation}\label{eq:live}
 U\le (1+2\delta)zm,\qquad
 N\ge (1-2\delta)Dz^2U .
\end{equation}

\smallgap\textit{One round.}
Independently mark each live block with probability $1-e^{-r}$,
where $r=h/(Dz^2)\le2\alpha^{258}$. All other marks are zero.
For estimating probabilities kill every cell hit by a mark, even if
two marks collide. For a live term of size $j$, the number $k$
of live blocks meeting it differs from the sum of its live degrees
by at most one. Hence $|rk-jh|\le4h\delta+r$. Its survival
probability $e^{-rk}$ differs from $e^{-jh}$ by at most
$4h\delta+r$. For each test require that the new live count be
within $\alpha^{80}d$ of its mean. This gives \eqref{eq:inv}
for $z'$, since the new error is bounded by
\[
 \delta z^j d+(4h\delta+r)(1+\delta)z^j d+\alpha^{80}d
 \le (1+9h)\delta z^j d
 \le \frac{\alpha^{16}}{(z')^{12}}(z')^j d .
\]
Here $r\le\alpha^{80}\le h\delta z^j$, and the ratio of successive
error allowances is $e^{(12-j)h}$.

\smallgap\textit{Concentration and collisions.}
A count depends on at most $2d^2$ marks, with oscillation at most
three per mark. We need to use the small marking probability.
For a function $f$ of one Bernoulli variable of mean $p$, let
$u=t(f(1)-f(0))$. For $|u|\le1$,
\[
 \E e^{t(f-\E f)}=e^{-pu}(1+p(e^u-1))\le e^{p u^2}.
\]
Averaging in that variable preserves the oscillation bounds in
other variables. Conditioning one variable at a time therefore
bounds the centred exponential moment of the new count by
$\exp(36\alpha^{258}d^2t^2)$ for $|t|\le1/3$. Taking
$t=\pm\alpha^{24}$ gives failure probability at most
$2\exp(-3\alpha^{104}d/4)$, since $d=\alpha^{-200}$.

Also forbid each ordered pair of intersecting distinct blocks to
be marked together, of probability at most $4\alpha^{516}$.
A mark occurs in at most $6d$ such pairs and at most $15d$ tests.
Use the asymmetric local lemma directly with common weight
$y=8\alpha^{516}$. The charge per coordinate is at most
$w=200\alpha^{316}$. As in \cref{lem:lll}, the product over
neighbours of a failure on $b$ marks is at least $e^{-2wb}$.
For collisions this exceeds $1/2$. For the other failures
\[
  2wb\le800\alpha^{116}d\le\alpha^{104}d/4,\qquad
  2\exp(-\alpha^{104}d/2)\le y
\]
for large $d$. Thus a successful round has probability at least
$\exp(-2wmD)\ge\exp(-400\alpha^{116}m)$.

Write $\mathcal S$ for the sets of marked live blocks in successful
outcomes of positive probability. Each $S\in\mathcal S$ has
probability $e^{-rN}(e^r-1)^{|S|}$. In particular, by \eqref{eq:live},
\begin{equation}\label{eq:round}
 \sum_{S\in\mathcal S}(r e^r)^{|S|}
 \ge\exp\{(1-2\delta)h U-400\alpha^{116}m\}.
\end{equation}

\smallgap\textit{Counting the outputs.}
Let $\mathcal Q$ consist of disjoint block families $Q$ leaving
at most $3\alpha d$ cells live in each singleton test, with
$m-|Q|\le3\alpha m$. Put
\[
 Z(P,z)=\sum_{\substack{Q\in\mathcal Q\\P\subseteq Q}}
              (Dz^2)^{-|Q\setminus P|}.
\]
We prove backwards through the rounds that
\begin{equation}\label{eq:back}
 Z(P,z)\ge\exp(-(2+20\alpha)mz)
\end{equation}
for every state satisfying \eqref{eq:inv}. At the stopping value,
$P\in\mathcal Q$ by \eqref{eq:inv} and \eqref{eq:live}, giving a term of one.
For the step, sum $(re^r)^{|S|}Z(P\cup S,z')$ over $S\in\mathcal S$.
Fix $Q\supseteq P$ in $\mathcal Q$ and put $q=|Q\setminus P|$.
A contribution requires $S\subseteq Q\setminus P$. For $s=|S|$,
divide this contribution by the weight of $Q$ in $Z(P,z)$. The ratio is
\[
 (re^r)^s(Dz^2)^q(D(z')^2)^{-(q-s)}
       =(he^r)^s e^{2h(q-s)} .
\]
Summing even over all subsets of $Q\setminus P$ gives a factor
\[
  \sum_{s=0}^q \binom qs(he^r)^s e^{2h(q-s)}
   =(he^r+e^{2h})^q \le e^{3hU},
\]
since $r\le2h$, $1+h\le e^h$ and $q\le U$. The induction hypothesis and
\eqref{eq:round} lower bound the same sum. The cost in the exponent
is at most
\[
 (2+2\delta)h U+400\alpha^{116}m
 \le (2+20\alpha)m(z-z'),
\]
by \eqref{eq:live}, $2\delta\le\alpha$,
$400\alpha^{116}\le\alpha h z$ and $1-e^{-h}\ge h(1-h)$.
This proves \eqref{eq:back} without counting different selection
orders as different colourings.

Finally $Z(\varnothing,1)\le|\mathcal Q|D^{-(1-3\alpha)m}$.
Thus $\log|\mathcal Q|\ge m(\log D-2-20\alpha-3\alpha\log D)$.
For large $d$, both $20\alpha+3\alpha\log D$ and $3\alpha$ are
at most $v$. The singleton tests on the vertex-colour cells give
the two required bounds.
\end{proof}

%% file: reserve.tex
\section{Completing the colour classes}\label{sec:reserve}

\begin{proof}[Proof of \cref{prop:far}]
Let $a_0=1/100000$ and let $s_0$ be an existence threshold obtained
from \cref{prop:near} with $R=\ceil{d^{a_0}}$. Hence for
$s\ge s_0$ it suffices to have expansion $s^{1-a_0}/2$ for
existence at degree $s$. Take
\[
 b=\min\{1/20000,a_0/8,c_0/1200\},\qquad x=d^b,\quad v=d^{-c_0}
\]
with $c_0$ from \cref{lem:partial}. Take $d$ large enough for that
lemma and for $x\ge\max(10^5,s_0,\tau)$. Then $x^{20000}\le d$,
$v\le x^{-1200}$ and $x^8\le d^{a_0}$.

Fix a reserve $R$ by \cref{lem:reserve}. Write $s$ for its degree,
$a=s/x^4$ and $D=d-s$. We have
\[
 d/(2x^2)\le s\le d/x^2,\qquad s\ge x^{16000},\qquad D\ge d/2.
\]
Use \cref{lem:partial} in $H=G\setminus R$ and fix one resulting
family $(M_i)$. Let $E_i$ be the set missed by $M_i$.

\smallgap\textit{Enlarging the uncovered sets.}
Set
\[
  p=x^{-500},\qquad \epsilon=ps/x^8 .
\]
For each $i$, partition the vertices into the edges of $M_i$ and
the singletons in $E_i$. Select blocks independently, also across
colours, with probability $p$. Let $Z_i$ be their union. We may
impose the following three conditions at once.
\begin{enumerate}
\item The double cover of $R[Z_i]$ has expansion at least $pa/64$.
\item Each vertex has between $ps-\epsilon$ and $ps+\epsilon$
neighbours in $Z_i$ along $R$, for each $i$.
\item Each edge of $R$ lies in at most $2p^2d$ of the $R[Z_i]$.
\end{enumerate}
For the first apply \cref{lem:vertices} on $\dbl R$ with both
copies of a vertex using the same decision. Use $B=4$, maximum
degree bound $2s$, $q=p$ and $\ell=x^{510}$, so
$\ell^{30}\le s$ and $128s\le\ell p a$. For the second,
\eqref{eq:osc} applies as $16\tau s\le\epsilon^2$.
For the third, the ends of an edge of $R$ are in different blocks
of each colour. Their joint inclusion probability is $p^2$.
The sum over colours has mean at most $p^2d$ and sum of squared
oscillations at most $2D$. Use $4\tau d\le(p^2d)^2$. A block
meets at most $2s$ edge tests. The total of $3D+1$ families fits
\cref{lem:lll}.

Delete the edges of $M_i$ meeting $Z_i$, leaving $J_i$.
The uncovered set is $T_i=Z_i\cup E_i$, of even size. We have
\begin{equation}\label{eq:holes}
 |d_{R[T_i]}(y)-ps|\le2\epsilon\quad (y\in T_i),\qquad
 \bd(\dbl{R[T_i]})\ge pa/128 .
\end{equation}
Indeed, every vertex has at most $vd\le\epsilon$ neighbours in
$E_i$ by \cref{lem:partial}. To see the expansion, put $h=pa/128$.
In the double cover the old vertices over $Z_i$ expand by $2h$.
Each new vertex has at least $ps-\epsilon\ge h$ old neighbours,
and each old one has at most $vd\le h$ new neighbours.
Orient a cut so that one side has at most half the old vertices.
If it has $k$ old and $j$ new vertices, the old boundary gives at
least $2hk$ edges. The new vertices on this side give at least
$hj-hk$ further edges to old vertices across the cut. This proves
\eqref{eq:holes}.

Any edge of $R$ lies in at most $2p^2d+2vd\le4p^2d$ of the
graphs $R[T_i]$, using the first condition of \cref{lem:partial}
at its two ends. Counting at a vertex $y$ gives
\begin{equation}\label{eq:multiplicity}
  (ps/2)\,|\{i:y\in T_i\}|\le4p^2d\,s,\qquad
  |\{i:y\in T_i\}|\le8pd ,
\end{equation}
since \eqref{eq:holes} gives minimum degree at least $ps/2$.

\smallgap\textit{Allocating reserve edges.}
Fix all the sets $T_i$. Give each edge of $R$ at most one colour.
Independently for each
edge, give probability $t=1/(4p^2d)$ to each colour $i$ for which
both ends are in $T_i$, leaving it free with the remaining probability.
The multiplicity bound makes this a probability distribution.
Write $B_i$ for the graph on $T_i$ assigned colour $i$.
Put
\[
  Q=tps=\frac{x^{500}s}{4d},\quad
  h=Q/x^5,\quad \delta=Q/x^8,\quad \eta=Q/x^7 .
\]
Then $x^{497}\le Q\le x^{500}$. For a fixed colour, the means of
the degrees are within $2t\epsilon$ of $Q$. Apply \eqref{eq:thin}
with $\theta=t$ and $b'=pa/128$. Indeed $tpa=Q/x^4$,
$96\tau\le tpa/128$ and $48\tau Q\le\delta^2$.
The $2D$ families of tests fit \cref{lem:lll}, even though the
different colours use common coordinates. We obtain disjoint $B_i$
with degrees in $[Q-\eta,Q+\eta]$ and double cover expansion at
least $h$, since $2t\epsilon+\delta\le\eta$ and $tpa/256\ge h$.

Each $T_i$ is even. For each nonempty one use \eqref{eq:splitcond}
with parameters $Q,h,\eta$ in place of $Q,a,\epsilon$ and
$\ell=x^{10}$. The inequalities follow from the bounds on $Q$.
This gives a balanced cut of expansion at least $h/128$, with
degrees within $3\eta/2$ of $Q/2$. Apply \cref{lem:flow} with
$z=\beta=1/2$ and constant demand $\floor{Q/4}$. The side sums agree
and $1+3\eta/4\le h/256$. The resulting regular bipartite graph
has positive degree, so it contains a perfect matching $F_i$.
Use the empty matching if $T_i$ is empty.

\smallgap\textit{Completion and multiplicity.}
The first $D$ colour classes are now the disjoint perfect matchings
$J_i\cup F_i$. The leftover graph $H'$ is $s$-regular.
By \eqref{eq:multiplicity} it has lost at most $8pd$ edges
of $R$ per vertex. Hence
\[
  \bd(H')\ge a-8pd\ge s/(2x^4)\ge s^{1-a_0}/2 ,
\]
using $s^2\ge d$ and $x^8\le d^{a_0}$. Since $s\ge s_0$,
existence at degree $s$ supplies the last $s$ colours.

Encode the partial colouring on $G\setminus R$ by its colours and
a blank symbol. The completed colouring on this domain, with the
last $s$ colours read as blanks, agrees with it outside
$H'\setminus R$. As $H'$ and $R$ are both $s$-regular,
\[
 |H'\setminus R|=|R\setminus H'|\le 8pM .
\]
By \cref{lem:hamming,lem:partial},
\[
 e^{(nD/2)(\log D-2-v)}
 \le \Col(G)\exp\{M(1/(d+1)+16p\log(d+1))\}.
\]
After taking logarithms and dividing by $M$, the deficit
$(\log d-2)-M^{-1}\log\Col(G)$ is at most the sum of
\[
 \frac{s}{d}(\log d-2),\quad
 \frac Dd\log(d/D),\quad
 \frac Dd v,\quad \frac1{d+1},\quad 16p\log(d+1).
\]
Each is at most $1/x$, since $s/d\le x^{-2}$,
$D\log(d/D)\le s$ and $\tau\le x$. This proves \cref{prop:far}.
\end{proof}

%% file: conclusion.tex
\section{Uniform thresholds}\label{sec:end}

\begin{proof}[Proof of \cref{thm:edge}]
For existence take $a_0=1/100000$. For every fixed $0<a\le a_0$,
the integer $R=\ceil{d^a}$ lies between $d^a$ and $d^{2a}$ for
large $d$. It satisfies \eqref{eq:scale}, since $80000a\le1$ and
$100\log(d+1)\le d^{a/2}$. The expansion in \eqref{eq:edge}
implies $\bd(G)\ge d/(2R)$. Hence \cref{prop:near} proves existence,
in particular for $a=a_0$ as used in \cref{prop:far}.

For counting use $b$ from \cref{prop:far} and take
$a=\min(a_0,b/2)$. If some cut leaves at most $d^{-b}M$ internal
edges, then $d^{-b}\le1/R$ and \cref{prop:near} gives lower error
at most $100\log(d+1)/R\le d^{-a/2}$. Otherwise \cref{prop:far}
applies, with lower error at most $5d^{-b}$. The upper error from
\cref{lem:count} is at most $32d^{-1/2}$ for large $d$. This proves
\eqref{eq:count}, for example with $c=\min(a/2,b)$ and $K=38$.
In particular the proof gives
\[
 b=1/800000,\qquad a=1/1600000,\qquad c=1/3200000.
\]
All the thresholds depend only on absolute constants.
\end{proof}

The centred-indicator calculation in the introduction now proves
\cref{thm:exist,thm:count}.

%% file: disclosure.tex
\section*{Use of artificial intelligence}

The author directed the project and selected the question and results.
Astra 6.3, used through Codex, developed the original arguments. It also
developed the vertex sampling argument, the integer adjustments and the
proof by rounds, wrote the manuscript and the Lean proofs, and checked
references. Separate sessions of the same model reviewed the arguments and
the manuscript and audited the formal statements. Claude Opus 5.6 (Anthropic) was used for a last literature
search, a last check of the formal statements and small edits of the text.
No human expert has reviewed the proofs.

%% file: main.bbl
\newpage
\begin{thebibliography}{99}

\bibitem{AF}
N. Alon and S. Friedland,
\emph{The maximum number of perfect matchings in graphs with a
given degree sequence}, \arxiv{0803.2578v2}, 2008.

\bibitem{LLL}
N. Alon and J. H. Spencer,
\emph{The Probabilistic Method}, third edition,
Wiley, 2008. \doi{10.1002/9780470277331}.

\bibitem{CHS}
M. Christoph, Z. Hunter and B. Sudakov,
\emph{Thinning and sprinkling: from robust sampling to almost
Hamiltonicity}, \arxiv{2609.30165}, 2026.

\bibitem{FFMYZ}
A. Ferber, B. Frederickson, D. Mao, L. Yepremyan and Y. Zhu,
\emph{Regular bipartite decompositions of pseudorandom graphs},
J. Combin. Theory Ser. B \textbf{179} (2026), 270--292.
\arxiv{2410.12981}. \doi{10.1016/j.jctb.2026.04.004}.

\bibitem{FHMV}
A. Ferber, J. Han, D. Mao and R. Vershynin,
\emph{Hamiltonicity of sparse pseudorandom graphs},
Combin. Probab. Comput. \textbf{34} (2025), 596--620.
\arxiv{2402.06177v2}. \doi{10.1017/S0963548325000070}.

\bibitem{FJ}
A. Ferber and V. Jain,
\emph{1-factorizations of pseudorandom graphs},
Random Structures Algorithms \textbf{57} (2020), 259--278.
\arxiv{1803.10361}. \doi{10.1002/rsa.20927}.

\bibitem{FJS}
A. Ferber, V. Jain and B. Sudakov,
\emph{Number of 1-factorizations of regular high-degree graphs},
Combinatorica \textbf{40} (2020), 315--344.
\arxiv{1803.10360v3}. \doi{10.1007/s00493-019-3970-y}.

\bibitem{Gurvits}
L. Gurvits,
\emph{Van der Waerden/Schrijver--Valiant like conjectures and
stable (aka hyperbolic) homogeneous polynomials: one theorem for all},
Electron. J. Combin. \textbf{15} (2008), R66.
\arxiv{0711.3496}.

\bibitem{HZ}
J. Hou and Y. Zhang,
\emph{Resolutions of random designs and regular hypergraphs},
\arxiv{2612.35504v1}, 2026.

\bibitem{LLMT}
B. Li, C. Li, A. Methuku and Y. Tang,
\emph{Hamiltonicity of regular vertex expanders at every density},
\arxiv{2608.26718v2}, 2026.

\bibitem{McD}
C. McDiarmid,
\emph{On the method of bounded differences},
in \emph{Surveys in Combinatorics, 1989}, Cambridge University Press,
1989, 148--188. \doi{10.1017/CBO9781107359949.008}.

\bibitem{dense}
E. Vine,
\emph{One-factorizations of dense pseudorandom regular graphs:
an asymptotic formula},
\href{https://hexagonmath.org/2612.08750v1}{Hexagon 2612.08750v1},
2026. \doi{10.5281/zenodo.25650718}.

\end{thebibliography}
